\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={A sharp simplex bound counting only positive weights in ReLU network compression},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 52A40, 68T07, 46E22, 60E15},
  pdfkeywords={regular simplex, ReLU networks, network compression, signed measures, arc-cosine kernel}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{bisector}{-0.649}{%
  \ifstrequal{#1}{e2}{1/4}{%
  \ifstrequal{#1}{e3}{0.2030}{%
  \ifstrequal{#1}{e4}{0.1886}{%
  \ifstrequal{#1}{loss10}{0.059}{%
  \ifstrequal{#1}{loss2}{0.363}{%
  \ifstrequal{#1}{signed}{0.2983}{%
  \ifstrequal{#1}{threshold}{471}{%
  \ifstrequal{#1}{unsigned}{0.3296}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{threshold}{four hundred seventy-one}{%
  \textbf{[MISSING WORD: #1]}}%
}

\title[A simplex bound counting only positive weights]{A sharp simplex bound counting only positive weights in ReLU network compression}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 24, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $11$ of $11$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/relu-simplex-conjecture-with-signed-weights}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Which directions should $M\ge2$ rectified linear units have when they replace a much wider random network? For Gaussian input, Amani, Bombari, Mondelli, Pukdee and Rini reduced the limiting problem to the maximum of an explicit function of $M$ unit vectors and conjectured that it is attained by the centered regular simplex. We prove this for every $M$ whose simplex exists in the given dimension, and show that only simplices attain it. The proof rests on a stronger bound. If real weights on unit vectors sum to one and at most $p\ge1$ of them are positive, the mean squared output is at least that of the uniform simplex with $p$ vertices, however much negative weight is used. We determine all cases of equality, also for signed measures. For random targets with more than $M$ units we bound how far the simplex is from optimal. In even dimension at least $2M$ we give examples in which the dependence on dimension and width has the right order, with a slower rate for two units. Companion page and archive: \url{https://mathdiscoveries.org/results/relu-simplex-conjecture-with-signed-weights}.
\end{abstract}

\maketitle

\section{Replacing a wide network by a narrow one}
Let $X$ be a standard Gaussian vector in $\mathbb R^d$, $d\ge1$. A rectified linear unit with direction $v$ on the unit sphere $S^{d-1}$ computes $\phi_v(X)=\max(v^{\mathsf T}X,0)$. A network of $M$ units with output weights $b\in\mathbb R^M$ computes
\[
 f_{V,b}=\frac1M\sum_{i=1}^M b_i\phi_{v_i}(X),\qquad V=(v_1,\dots,v_M).
\]
Suppose that such a network has to replace a much wider one, with $N$ units, random directions $w_n$ and random weights $a_n$ of mean $\mu\ne0$. Amani, Bombari, Mondelli, Pukdee and Rini~\cite{ABMPR} showed that, under their assumptions on these laws and on the size of the output weights, the mean squared error is then close to a \emph{limit loss} with high probability when $d$ and $N$ are large. Its first term $C_W$ depends on the sampled directions and weights. The part that depends on $V,b$ does not. With $c=1/(2\pi)$, $z=M^{-1}\sum_i b_i$ and the Gram matrix $G_{ij}=\mathbb E\,\phi_{v_i}\phi_{v_j}$ it is
\begin{equation}\label{eq:limit}
 \widetilde L(V,b)=C_W-2c\mu z+M^{-2}b^{\mathsf T}Gb ,
\end{equation}
where $C_W$ is the second moment of the wide network. Minimizing over $b$ leaves the problem of maximizing
\begin{equation}\label{eq:R}
 R(V)=\mathbf 1^{\mathsf T}G^{+}\mathbf 1
\end{equation}
over the directions, where $G^+$ is the Moore--Penrose inverse and $\mathbf 1$ the vector of ones. They conjectured that the maximum is attained when $v_i^{\mathsf T}v_j=-1/(M-1)$ for all $i\ne j$, and proved this for $M=2$. We prove for every $M$ that $R(V)\le1/E_M$, with equality exactly on $M$-simplices, which exist when $d\ge M-1$. It follows from a bound in which only the number of positive weights counts.

\subsection{The bound}
The entries of $G$ are values of the arc-cosine kernel~\cite{CS}
\begin{equation}\label{eq:g}
 g(s)=\frac{\sqrt{1-s^2}+s(\pi-\arccos s)}{2\pi},\qquad \mathbb E\,\phi_u\phi_v=g(u^{\mathsf T}v).
\end{equation}
For an integer $p\ge2$ put $s_p=-1/(p-1)$. A \emph{$p$-simplex} is a set $U$ of $p$ unit vectors with inner products $s_p$ between distinct members. A $1$-simplex is a single unit vector. Let $\omega_U$ be the uniform probability measure on $U$ and
\[
 E_1=\tfrac12,\qquad E_p=\frac{g(1)+(p-1)g(s_p)}p\quad(p\ge2).
\]
Thus $E_p$ is the second moment of the average of the $p$ units with directions in $U$. For example $E_2=\val{e2}$, $E_3\approx\val{e3}$ and $E_4\approx\val{e4}$.

\begin{theorem}[Signed measures]\label{thm:main}
Let $p\ge1$ and let $\nu$ be a finite signed Borel measure on $S^{d-1}$ of total mass one whose positive part is carried by at most $p$ points. Then
\[
 Q(\nu)=\iint g(u^{\mathsf T}v)\,d\nu(u)\,d\nu(v)=\mathbb E\Bigl(\int\phi_v\,d\nu(v)\Bigr)^2\ge E_p .
\]
Equality holds exactly for a unit point mass if $p=1$, for $\omega_U$ with $U$ an antipodal pair if $p=2$, and for
\[
 \nu=(1+\tau)\,\omega_U-\tau\,\omega_{-U},\qquad \tau\ge0,
\]
with $U$ a $p$-simplex if $p\ge3$.
\end{theorem}

The negative part may be diffuse and have any mass. Since $\mathbb E\,\phi_v=1/\sqrt{2\pi}$ for every $v$, the theorem also says that $\int\phi_v\,d\nu$ has variance at least $E_p-c$. For lists of vectors it reads as follows.

\begin{corollary}[Finite lists]\label{cor:lists}
Let $v_1,\dots,v_n$ be unit vectors and $x_1,\dots,x_n$ real numbers of sum one, at most $p$ of them positive. Then $\sum_{i,j}x_ix_jg(v_i^{\mathsf T}v_j)\ge E_p$. For $n=p$ equality means that every $x_i=1/p$ and that $v_i^{\mathsf T}v_j=s_p$ for $i\ne j$.
\end{corollary}

\begin{corollary}[Equality for lists]\label{cor:listeq}
For lists as in Corollary~\ref{cor:lists} of any length $n$, equality holds if and only if $\sum_ix_i\delta_{v_i}$ is one of the measures of equality in Theorem~\ref{thm:main}.
\end{corollary}

Negative weights do help when the directions are prescribed. Take two orthonormal vectors and their normalized sum. Over all weights of sum one the least value of $\sum_{i,j}x_ix_jg(v_i^{\mathsf T}v_j)$ is about $\val{signed}$, attained with weight about $\val{bisector}$ on the third vector. Over nonnegative weights it is $\frac14+\frac1{4\pi}\approx\val{unsigned}$. By Corollary~\ref{cor:lists} no choice of directions brings two positive weights and any negative ones below $E_2=\val{e2}$.

\begin{proposition}[Attainment]\label{prop:attain}
A $p$-simplex exists in $\mathbb R^d$ if and only if $d\ge p-1$, and these are the dimensions in which the bound $E_p$ is attained.
\end{proposition}

\begin{proposition}[Monotonicity]\label{prop:decrease}
If $1\le p<q$, then $E_q<E_p$.
\end{proposition}

\subsection{Consequences for compression}
\begin{theorem}[Frame conjecture]\label{thm:frame}
Let $M\ge2$ and let $V$ be any list of $M$ unit vectors in $\mathbb R^d$. Then
\[
 R(V)=\Bigl(\min_{\mathbf 1^{\mathsf T}x=1}x^{\mathsf T}Gx\Bigr)^{-1}\le\frac1{E_M},
\]
also when $G$ is singular, with equality if and only if $V$ is an $M$-simplex. On an $M$-simplex the minimizer $x=\mathbf 1/M$ is unique.
\end{theorem}

For $d\ge M-1$ this is the conjecture of~\cite[Section V]{ABMPR}, with uniqueness. For $d<M-1$ the inequality is strict for every $V$. On a line $R(V)$ is twice the number of different directions in $V$, because $g(1)=\frac12$ and $g(-1)=0$. So the maximum is $4$ if $d=1$. We do not determine it for $2\le d<M-1$.

The number of positive weights has a direct meaning in the loss~\eqref{eq:limit}. Call the unit $i$ \emph{aligned} if $\mu b_i>0$.

\begin{theorem}[Limit loss]\label{thm:limit}
Let $1\le p\le M$, $M\ge2$, $d\ge p-1$, $\mu\ne0$ and $0\le B\le\infty$. Let $z_p$ be the point of $[-pB/M,pB/M]$ nearest to $c\mu/E_p$. Among all $V$ and all $b$ with $|b_i|\le B$ and at most $p$ aligned units, the minimum of $\widetilde L$ is
\[
 C_W-2c\mu z_p+E_pz_p^2 .
\]
If $B>0$, the minimizers are exactly the admissible pairs with $z=z_p$ for which $\sum_ib_i\delta_{v_i}/(Mz)$ is a measure of equality in Theorem~\ref{thm:main}. For $p=M$ these are the $M$-simplices with $b=z_M\mathbf 1$.
\end{theorem}

So units that are not aligned never lower the optimal limit loss. The theorem also gives the price of a small $M$. For $B=\infty$ and $p=M$ the minimum is $C_W-c^2\mu^2/E_M$. It decreases to $C_W-c\mu^2$ as $M\to\infty$, and exceeds this limit by $c\mu^2(1-c/E_M)$. The factor $1-c/E_M$ is about $\val{loss2}$ for $M=2$ and $\val{loss10}$ for $M=10$, and $M(1-c/E_M)\to\frac\pi2-1$ by~\eqref{eq:Ep}.

Our last results compare the simplex with the actual loss
\[
 L(V,b)=\mathbb E_X\bigl(f_W-f_{V,b}\bigr)^2,\qquad f_W=\frac1N\sum_{n=1}^N a_n\phi_{w_n}.
\]
The assumptions are those of~\cite{ABMPR}. The $w_n$ are independent with a common law on $S^{d-1}$ of mean zero such that
\begin{equation}\label{eq:sub}
 \inf\{q>0:\mathbb E\,e^{(u^{\mathsf T}w_n)^2/q^2}\le2\}\le\frac{\sigma}{\sqrt d}\quad\text{for all }u\in S^{d-1}.
\end{equation}
The $a_n$ are independent of each other and of the $w_n$, identically distributed, with $|a_n|\le A$ and mean $\mu\ne0$.

\begin{theorem}[Random targets]\label{thm:finite}
There is a universal constant $C$ such that the following holds for $2\le M<N$, $d\ge M-1$ and $t>0$. With probability at least $1-3e^{-t^2/2}-e^{-d}$ over the target, all three statements are true.
\begin{enumerate}[label=(\roman*)]
\item For all $M$-simplices $U,U'$, all finite $B\ge0$ and all $b\in[-B,B]^M$,
\[
 |L(U,b)-L(U',b)|\le CAB\Bigl(\frac{\sigma^2}d+\frac{t(1+\sigma)}{\sqrt N}\Bigr),
\]
and the minima of $L(U,\cdot)$ and $L(U',\cdot)$ over $[-B,B]^M$ differ by at most the same amount.
\item For every $M$-simplex $U$ and $0\le B\le\infty$,
\[
 0\le L(U,z_M\mathbf 1)-\inf L(V,b)\le CA^2\Bigl[\sigma^2\Bigl(\frac1d+\frac1N\Bigr)+\frac{t^2}N\Bigr].
\]
The infimum is over $|b_i|\le B$ and all lists $V$ of $M$ unit vectors if $M\ge3$, and over antipodal pairs $V$ if $M=2$.
\item For $M=2$ and the infimum over all pairs $V$, the bound in (ii) holds with the additional term $CA^2(t/\sqrt N)^{3/2}$.
\end{enumerate}
\end{theorem}

Part (i) is the clause of the conjecture on the orientation of the simplex. With probability at least $1-4e^{-t^2/16}-2e^{-d}$ it already follows from the uniform estimate in~\cite[Theorem~1]{ABMPR}, because $L(U,b)$ and $L(U',b)$ differ only in the term that is linear in $b$. We include it for completeness. Parts (ii) and (iii) have error terms of smaller order in $N$ and allow unrestricted coefficients, $B=\infty$. For $M\ge3$ part (ii) compares the simplex with every network of $M$ units. It bounds a difference of losses and does not say that a simplex is optimal for a given target. We have not tried to find a good constant. By~\eqref{eq:sub} we have $\sigma^2\ge1/\log2$, and the gap is always at most $\gamma A^2$ with $\gamma=(\frac1{\sqrt2}+\sqrt c)^2$. So (ii) says something only if $d$ and $N$ are larger than $C/(\gamma\log2)$. The statement checked in Lean asserts only that some $C$ exists. Its proof uses $C=400$, for which this number exceeds $\val{threshold}$. In the worst case the rates in (ii) and (iii) are of the right order, by Theorem~\ref{thm:sharp}.

\begin{theorem}[Lower bounds]\label{thm:sharp}
Let $2\le M<N$ and let $d\ge2M$ be even. There are a law on $S^{d-1}$ satisfying the assumptions with $\sigma=4$ and finite support, and an $M$-simplex $U$, such that for $a_n=1$ and every $B\in[1,\infty]$ the following holds.
\begin{enumerate}[label=(\roman*)]
\item For every sample there is an $M$-simplex $V$ with
\[
 L(U,z_M\mathbf 1)-L(V,z_M\mathbf 1)\ge\frac1{200}\Bigl(\frac1d+\frac1N\Bigr).
\]
\item If $M=2$, then with probability at least $1-16/d$
\[
 L(U,z_2\mathbf 1)-\inf L(V,b)\ge\frac1{200}\Bigl(\frac1d+\frac1{N^{3/4}}\Bigr),
\]
where the infimum is over all pairs $V$ and $|b_i|\le B$.
\end{enumerate}
\end{theorem}

\subsection{Prior work}
Amani et al.~\cite{ABMPR} state the conjecture, compute $R=1/E_M$ on simplices and prove the case $M=2$. A formalization of their paper by Google DeepMind~\cite{GDM} proves the same case and records the general statement as an open predicate.

For weights of one sign the bound follows from known arguments. A tangent to a convex kernel at $s_p$ gives a lower bound for all terms with $i\ne j$. Cohn and Kumar~\cite[pp.~104, 121]{CK} treat equal charges in this way and note that the method extends to unequal charges of the same sign, a remark they credit to Yudin~\cite{Y}. Borodachov, Boyvalenkov, Dragnev, Hardin, Saff and Stoyanova give versions for positive weights~\cite[Theorem~2.1]{BW} and for nonnegative weights and kernels $f((u^{\mathsf T}v)^2)$~\cite[Proposition~7.8]{BP}. The sign matters in this step, since a product $x_ix_j<0$ reverses the tangent inequality. Without a limit on the positive atoms, Matzke~\cite[Theorem~3.2.5]{Mz} characterizes the kernels whose energy is minimized over signed measures of mass one by the invariant measure. We need a bound between these two situations. The regular simplex is also extremal for the maximum of standard Gaussian variables by recent work of Mulgund~\cite[Theorem~1.1]{Mu}, a different functional without weights.

The searches logged in the archive found no earlier proof of the conjecture for $M\ge3$ and no lower bound that counts only the positive atoms of a signed measure. They covered preprint servers, citation databases and public repositories of proposed solutions to open problems. Unindexed, private and paywalled works were not covered. We make no claim of priority.

\subsection{Idea of the proof}
Suppose that a square integrable $Z$ and a number $\lambda>0$ satisfy $\mathbb E\,Z\phi_v\le\lambda$ for all $v$, with equality at the positive atoms of $\nu$. Integrating against $\nu$ gives $\mathbb E\,Z\!\int\!\phi_v\,d\nu\ge\lambda$, whatever the negative part is, and $Q(\nu)\ge\lambda^2/\|Z\|^2$ by Cauchy--Schwarz. The difficulty is to find such a $Z$ for positive atoms in an arbitrary position. There are two constructions. First, for $p\ge3$ we write the even part of $g$ as an infinite nesting of squares and build $Z$ from inside out by orthogonal projections. The errors in this construction are of second order in the distance from the affine hull of the positive atoms to the origin. Second, for two atoms close to an antipodal pair the excess of $Q$ can be of third order, as for two equal weights, see~\eqref{eq:cubic}, so this case needs a separate, explicit $Z$.

\section{The kernel}\label{sec:kernel}
\begin{lemma}[Gaussian kernel]\label{lem:gauss}
For unit vectors $u,v$ we have $\mathbb E\,\phi_u\phi_v=g(u^{\mathsf T}v)$.
\end{lemma}
\begin{proof}
If $v=u$, the moment is $\mathbb E\max(u^{\mathsf T}X,0)^2=1/2=g(1)$. If $v=-u$, the product vanishes and $g(-1)=0$. Otherwise let $\theta$ be the angle between $u$ and $v$. In polar coordinates of their plane the two projections of $X$ are $\varrho\cos\eta$ and $\varrho\cos(\eta-\theta)$ with $\eta$ uniform and independent of $\varrho$, and $\mathbb E\varrho^2=2$. Integrating $\cos\eta\cos(\eta-\theta)/\pi$ over $[\theta-\pi/2,\pi/2]$ gives $g(\cos\theta)$.
\end{proof}

\begin{lemma}[Gaussian energy]\label{lem:energy}
For unit vectors $v_1,\dots,v_n$ and real $x_1,\dots,x_n$,
\[
 \mathbb E\Bigl(\sum_ix_i\phi_{v_i}\Bigr)^2=\sum_{i,j}x_ix_jg(v_i^{\mathsf T}v_j).
\]
\end{lemma}
\begin{proof}
Expand the square and apply Lemma~\ref{lem:gauss} to every term.
\end{proof}

On $(-1,1)$ we have
\[
 g'(s)=\frac{\pi-\arccos s}{2\pi},\qquad g''(s)=\frac1{2\pi\sqrt{1-s^2}} .
\]
Expanding $g''$ and integrating twice,
\[
 g(s)=c+\tfrac14s+K(s),\qquad K(s)=\sum_{k\ge1}\kappa_ks^{2k},
\]
\begin{equation}\label{eq:kappa}
 \kappa_{k+1}=\frac1{2\pi}\cdot\frac{\binom{2k}k}{4^k}\cdot\frac1{2k+1}\cdot\frac1{2k+2}\quad(k\ge0),
\end{equation}
with uniform convergence on $[-1,1]$. Put
\[
 a=\kappa_1=\frac1{4\pi}=\frac c2,\qquad D=K(1)=\tfrac14-c,\qquad \rho=D-a .
\]
From $\pi<22/7$ we get the three inequalities used below,
\begin{equation}\label{eq:num}
 4a-2D-8D^2>0,\qquad 2\rho<a,\qquad \rho<\tfrac29a .
\end{equation}
They say $8c(1-c)>1$, $7c>1$ and $29c>\tfrac92$, respectively.

For a signed measure $\nu$ of mass one write $\nu=\nu^+-\nu^-$ for its Jordan decomposition,
\[
 h=\int v\,d\nu(v),\qquad T_k=\int v^{\otimes k}(v^{\otimes k})^{\mathsf T}d\nu(v).
\]
Norms of matrices and operators are Hilbert--Schmidt norms. Since powers of $u^{\mathsf T}v$ are inner products of tensor powers,
\begin{equation}\label{eq:energy}
 Q(\nu)=c+\tfrac14\|h\|^2+\sum_{k\ge1}\kappa_k\|T_k\|^2 .
\end{equation}
The identity with the Gaussian second moment in Theorem~\ref{thm:main} is Fubini's theorem, because $|\phi_v(X)|\le\|X\|$.

\begin{lemma}\label{lem:rank}
If $\nu$ has mass one and at most $p$ positive atoms carry $\nu^+$, then $\|T_k\|^2\ge1/p$ for all $k$.
\end{lemma}
\begin{proof}
Let $P$ project onto the span of $u^{\otimes k}$ for the positive atoms $u$. Then $\langle P,T_k\rangle=\int\|Pv^{\otimes k}\|^2d\nu(v)\ge1$, since the integrand is one at the positive atoms and at most one elsewhere. Also $\|P\|^2\le p$.
\end{proof}

Evaluating~\eqref{eq:energy} at $\omega_U$, where $h=0$, gives for $p\ge2$
\begin{equation}\label{eq:Ep}
 E_p=c+\sum_{k\ge1}\kappa_k\frac{1+(p-1)^{1-2k}}p .
\end{equation}

\begin{proof}[Proof of Propositions~\ref{prop:attain} and~\ref{prop:decrease}]
Every term of~\eqref{eq:Ep} decreases strictly in $p\ge2$, and $E_2=1/4<E_1$. For $p\ge2$ the Gram matrix of a $p$-simplex is $\frac p{p-1}(I-\mathbf 1\mathbf 1^{\mathsf T}/p)$, which is positive semidefinite of rank $p-1$. So it is realized in $\mathbb R^d$ exactly for $d\ge p-1$. For $p=1$ a single unit vector exists since $d\ge1$. The statement on attainment follows from the cases of equality in Theorem~\ref{thm:main}.
\end{proof}

By monotonicity it suffices to prove Theorem~\ref{thm:main} for measures with \emph{exactly} $p$ positive atoms $u_1,\dots,u_p$. If there are fewer, the bound for their number is larger than $E_p$. For $p=1$ we have $u_1^{\mathsf T}h\ge1$, and~\eqref{eq:energy} with Lemma~\ref{lem:rank} gives $Q\ge c+\frac14+D=\frac12$. The first inequality is strict if $\nu^-\ne0$, because $\nu^-$ gives no mass to $u_1$.

\section{A nesting of squares}\label{sec:nest}
For $p\ge3$ Lemma~\ref{lem:rank} is not enough. Already for $k=1$ the simplex has $\|T_1\|^2=1/(p-1)$. The next lemma provides the structure which replaces it.

\begin{lemma}\label{lem:nest}
There are even power series $K_1=K,K_2,K_3,\dots$ on $[-1,1]$ in which every coefficient of degree $2,4,6,\dots$ is positive and there is no constant term, and numbers $\alpha_j>0$, such that
\begin{equation}\label{eq:nest}
 K_j(s)=\alpha_js^2+K_{j+1}(s)^2 .
\end{equation}
Moreover $\alpha_1=a$ and $K_j(1)\le1$.
\end{lemma}
\begin{proof}
Let $\mathcal S$ be the class of functions $f(y)=\int_{[0,1]}(1-ry)^{-1}d\gamma(r)$, $0\le y<1$, with a finite positive measure $\gamma$ not concentrated at zero and $f(1)=\lim_{y\to1}f(y)<\infty$. The Taylor coefficients of $f$ are the moments of $\gamma$, all positive. We need two operations.

\emph{Shift.} If $f\in\mathcal S$, then $(f(y)-f(0))/y$ is in $\mathcal S$, with the measure $r\,d\gamma$.

\emph{Square root.} If $f\in\mathcal S$, then $\sqrt f\in\mathcal S$. To see this, let $S$ be multiplication by $r$ on $L^2(\gamma)$ and $e$ the constant function one, so that $f(y)=\langle e,(I-yS)^{-1}e\rangle$. For $\lambda>0$ put $B=I+ee^*/\lambda$. The formula for the inverse of a rank one perturbation gives
\[
 \frac{f(y)}{\lambda+f(y)}=\frac1\lambda\langle e,(B-yS)^{-1}e\rangle=\frac1\lambda\bigl\langle e',(I-yS')^{-1}e'\bigr\rangle
\]
with $e'=B^{-1/2}e$ and $S'=B^{-1/2}SB^{-1/2}$. Since $0\le S\le I\le B$, we have $0\le S'\le I$, and the spectral measure of $S'$ at $e'$ represents the left side as $\int(1-ry)^{-1}d\gamma_\lambda(r)$ with $\gamma_\lambda\ge0$ on $[0,1]$. These measures depend continuously on $\lambda$ when tested against continuous functions. Integrating them with weight $d\lambda/(\pi\sqrt\lambda)$ and using
\[
 \frac1\pi\int_0^\infty\frac x{\lambda+x}\frac{d\lambda}{\sqrt\lambda}=\sqrt x\qquad(x\ge0)
\]
at $x=f(0)$ gives a finite measure, and at $x=f(y)$ the representation of $\sqrt f$. The measure is not concentrated at zero because $\sqrt f$ is not constant.

Now write $K(s)=s^2f_1(s^2)$. By~\eqref{eq:kappa} the coefficients of $f_1$ are $1/(2\pi)$ times products of the $k$th moments of the arcsine law on $[0,1]$, of $dr/(2\sqrt r)$ and of $dr/2$. A product of moments is the moment of the image of the product measure under multiplication. So $f_1\in\mathcal S$. Put $f_{j+1}=\sqrt{(f_j-f_j(0))/y}$, $K_j(s)=s^2f_j(s^2)$ and $\alpha_j=f_j(0)$. This is~\eqref{eq:nest}. Finally $K_{j+1}(1)^2=K_j(1)-\alpha_j$, and $K_1(1)=D<1$.
\end{proof}

\section{Three or more positive atoms}\label{sec:three}
Let $p\ge3$, $m=p-1\ge2$, and let $u_1,\dots,u_p$ be the positive atoms of $\nu$, in any position. Put
\[
 e_j=\frac{K_j(1)+mK_j(-1/m)}p,\qquad\text{so that }E_p=c+e_1 .
\]
Let $H$ be the span of the differences $u_i-u_1$, with orthogonal projection $P_H$. All positive atoms have the same component $w=(I-P_H)u_i$. Write $r=\|w\|$ and $y(v)=\|P_Hv\|^2$. Then $y(u_i)=1-r^2$ and $\dim H\le m$.

\subsection{Test vectors}
Fix a depth $n\ge1$. Let $F_{n+1}$ be the feature map of $K_{n+1}$ given by its power series, whose component of degree $2k$ is $v^{\otimes2k}$ times the square root of the coefficient. For $j=n,\dots,1$ put
\[
 F_j(v)=\bigl(\sqrt{\alpha_j}\,vv^{\mathsf T},\ F_{j+1}(v)F_{j+1}(v)^*\bigr).
\]
By~\eqref{eq:nest}, $\langle F_j(u),F_j(v)\rangle=K_j(u^{\mathsf T}v)$ for unit vectors $u,v$.

\begin{lemma}\label{lem:test}
There are vectors $Z_j$ and polynomials $q_j$ with nonnegative coefficients, $1\le j\le n+1$, such that $\|Z_j\|^2\le e_j$, $q_j(1)\le e_j$ and
\begin{equation}\label{eq:test}
 0\le\langle Z_j,F_j(v)\rangle\le q_j(y(v))\qquad(v\in S^{d-1}),
\end{equation}
with equality on the right at every $u_i$. The polynomial $q=q_1$ satisfies $e_1-q(1)\le2^{-n}$ and, on $[0,1]$,
\begin{equation}\label{eq:q}
 \frac am\le q'\le\frac Dm,\qquad (1-y)q''(y)\le\frac\rho m .
\end{equation}
\end{lemma}
\begin{proof}
Start with $Z_{n+1}=0$, $q_{n+1}=0$. Suppose that $Z_{j+1}$ and $q_{j+1}$ are given. Abbreviate
\[
 L=K_{j+1}(1),\ \ l=K_{j+1}(-1/m),\ \ b=\frac{L-l}p,\ \ e=e_{j+1}=b+l .
\]
All coefficients of $K_{j+1}$ are positive and start in degree two, so $0<l\le L/m^2$ and $b>0$. Let $P$ project onto the span of $F_{j+1}(u_1),\dots,F_{j+1}(u_p)$ and set
\begin{align*}
 Z_j&=\Bigl(\frac{\sqrt{\alpha_j}}mP_H,\ bP+\frac leZ_{j+1}Z_{j+1}^*\Bigr),\\
 q_j(y)&=\frac{\alpha_j}my+bL+\frac leq_{j+1}(y)^2 .
\end{align*}
The product of $Z_j$ with $F_j(v)$ is
\[
 \frac{\alpha_j}my(v)+b\|PF_{j+1}(v)\|^2+\frac le\langle Z_{j+1},F_{j+1}(v)\rangle^2 .
\]
The middle term is at most $b\|F_{j+1}(v)\|^2=bL$, with equality at each $u_i$. This proves~\eqref{eq:test}. For the norm use $\|P_H\|^2\le m$, $\|P\|^2\le p$ and $\|PZ_{j+1}\|^2,\|Z_{j+1}\|^2\le e$. Then
\[
 \|Z_j\|^2\le\frac{\alpha_j}m+pb^2+2bl+l^2=e_j .
\]
The last equality follows from~\eqref{eq:nest} and
\[
 \frac{L^2+ml^2}p=pb^2+2bl+l^2=bL+le,\qquad L=l+pb .
\]
It also gives $e_j-q_j(1)=\frac le(e^2-q_{j+1}(1)^2)$, which lies between $0$ and $2l(e-q_{j+1}(1))$. As $2l\le2L/m^2\le1/2$ and $e_{n+1}\le1$, we get $e_1-q_1(1)\le2^{-n}$. In the same way
\[
 q_j'(1)\le\frac{\alpha_j}m+2l\,q_{j+1}'(1)\le\frac{\alpha_j+L^2}m=\frac{K_j(1)}m
\]
by downward induction, since $2lL\le L^2$. As $q$ has nonnegative coefficients and linear coefficient at least $a/m$, the first part of~\eqref{eq:q} follows. For $k\ge2$ and $0\le y\le1$ we have $(k-1)(1-y)y^{k-2}\le1$. Hence $(1-y)q''(y)\le q'(1)-a/m\le\rho/m$.
\end{proof}

\subsection{Proof of the inequality}
Consider $z\mapsto q(1-\|z\|^2)$ on the unit ball of $H^\perp$. Its Hessian $-2q'I+4q''zz^{\mathsf T}$ is at most $(-2a+4\rho)I/m<0$ by~\eqref{eq:q} and~\eqref{eq:num}. So the function is concave and lies below its tangent at $w$. With $z=(I-P_H)v$, for which $y(v)=1-\|z\|^2$ and $w^{\mathsf T}z=w^{\mathsf T}v$, and with $k=q'(1-r^2)$, this gives
\[
 \langle Z_1,F_1(v)\rangle\le q(1-r^2)+2k(r^2-w^{\mathsf T}v),
\]
with equality at every $u_i$. The step $j=1$ of the construction leaves the additional slack $b\|(I-P)F_2(v)\|^2$, with $b,P$ of that step. Integrate against $\nu$ and put $Y=\int F_1\,d\nu$. The negative part enters with the right sign, so
\[
 \langle Z_1,Y\rangle\ge q(1-r^2)+2k(r^2-w^{\mathsf T}h)+J,
\]
\begin{equation}\label{eq:J}
 J=b\int\|(I-P)F_2(v)\|^2\,d\nu^-(v)\ge0 .
\end{equation}
The distance of $F_2(v)$ to the span of the $F_2(u_i)$ depends only on $K_2$. So $J$ does not depend on the depth $n$.

Now $Q-c-\frac14\|h\|^2=\|Y\|^2\ge2\langle Z_1,Y\rangle-e_1$, and $q(1-r^2)\ge q(1)-r^2q'(1)\ge e_1-2^{-n}-r^2D/m$. Together,
\begin{align*}
 Q-E_p\ge{}&2J-2^{1-n}+\tfrac14\|h\|^2-4k\,w^{\mathsf T}h\\
 &+\Bigl(4k-\frac{2D}m\Bigr)r^2 .
\end{align*}
Completing the square in $h$ and using $a/m\le k\le D/m$ and $m\ge2$, the last three terms are at least
\[
 \tfrac14\|h-8kw\|^2+\frac{4a-2D-8D^2}m\,r^2 .
\]
The coefficient of $r^2$ is positive by~\eqref{eq:num} and independent of $n$. Letting $n\to\infty$ proves $Q\ge E_p$. Equality forces $J=0$ and $r=0$, and then $h=0$.

\subsection{Equality}
Let $Q=E_p$. We first locate the negative part. The vectors $F_2(v)$ for representatives $v$ of finitely many distinct lines are linearly independent. Indeed, if $\sum_ic_iF_2(v_i)=0$, then $\sum_ic_iv_i^{\otimes2k}=0$ for all $k\ge1$ because every coefficient of $K_2$ is positive. The inner product with $v_j^{\otimes2k}$ tends to $c_j$ as $k\to\infty$. Since $F_2(-v)=F_2(v)$, the condition $J=0$ says that $\nu^-$ is carried by the lines through the positive atoms.

These lines lie in $H$, as $r=0$. Since $K$ is even, we may add the masses on each line. Suppose that fewer than $p$ lines have positive net mass. Then the argument of Lemma~\ref{lem:rank} gives $\sum_k\kappa_k\|T_k\|^2\ge D/m$. But $(1+m^{1-2k})/(m+1)\le1/m$, strictly for $k\ge2$, so $D/m>e_1$, a contradiction. Hence the $u_i$ span $p$ different lines, with positive net masses $x_i$ of sum one.

The matrix $\sum_ix_iu_iu_i^{\mathsf T}$ has trace one and rank at most $m$. So
\begin{equation}\label{eq:welch}
 \sum_{i,j}x_ix_j(u_i^{\mathsf T}u_j)^2\ge\frac1m,
\end{equation}
with equality only if the matrix is $P_H/m$ and $\dim H=m$. The function $\psi(y)=\sum_k\kappa_ky^k$ is strictly convex. Let $A'+B'y$ be its tangent at $1/m^2$. Then $B'>0$ and $\psi(1)-A'-B'=J'>0$. We use the tangent for $i\ne j$ and the exact value for $i=j$, and obtain
\[
 e_1=\sum_{i,j}x_ix_j\psi\bigl((u_i^{\mathsf T}u_j)^2\bigr)\ge A'+\frac{B'}m+J'\sum_ix_i^2\ge A'+\frac{B'}m+\frac{J'}p .
\]
The right side is $e_1$, as one sees on a simplex. So $x_i=1/p$ for all $i$ and $\sum_iu_iu_i^{\mathsf T}=\frac pmP_H$. The Gram matrix of the $u_i$ is therefore $\frac pm(I-\zeta\zeta^{\mathsf T})$ with a unit vector $\zeta$, and its diagonal shows $\zeta_i^2=1/p$.

Let $t_i\ge0$ be the mass of $\nu^-$ at $-u_i$. Then $\nu^+$ has mass $1/p+t_i$ at $u_i$, and $h=0$ says $\sum_i(1/p+2t_i)u_i=0$. The vector $(1/p+2t_i)_i$ is positive and lies in the kernel of the Gram matrix, which is spanned by $\zeta$. So $\zeta$ has constant sign, all $t_i$ agree, and $u_i^{\mathsf T}u_j=-\frac pm\cdot\frac1p=-\frac1m$ for $i\ne j$. This is the family in Theorem~\ref{thm:main} with $\tau=pt_i$. Conversely every member has $h=0$ and mass $1/p$ on each line, so that $Q=E_p$ by~\eqref{eq:energy}.

\section{Two positive atoms}\label{sec:two}
Here $E_2=c+D=\frac14$. If the positive atoms are $\pm u$, then $\int(u^{\mathsf T}v)^{2k}d\nu(v)\ge1$ and so $\|T_k\|\ge1$ for all $k$. Hence $Q\ge\frac14$. Equality excludes negative mass, by the strict inequality for $k=1$, and requires $h=0$. This leaves $\omega_{\{u,-u\}}$. We show that $Q>\frac14$ in all other cases. Choose orthonormal vectors $\epsilon_1,\epsilon_2$ in the plane of the positive atoms with
\[
 u_\pm=\pm C\epsilon_1+S\epsilon_2,\quad C=\cos\theta,\quad S=\sin\theta,\quad 0<\theta<\tfrac\pi2 .
\]

\subsection{Atoms at most a right angle apart}
Let $\theta\ge\pi/4$, so that $u_+^{\mathsf T}u_-=-\cos2\theta\ge0$.
Let $T=\int(1,v)(1,v)^{\mathsf T}d\nu(v)$ and let $P$ project onto the span of $(1,u_+)$ and $(1,u_-)$. As in Lemma~\ref{lem:rank}, now with $\|(1,v)\|^2=2$, we have $\langle T,P\rangle\ge2$. The span contains $(0,\epsilon_1)$ and $(1,S\epsilon_2)$, so $P_{00}=1/(1+S^2)\le\frac23$, while $T_{00}=1$. Thus
\begin{align*}
 1+2\|h\|^2+\|T_1\|^2&=\|T\|^2\\
 &=2\langle T,P\rangle-\|P\|^2+\|T-P\|^2\ge2+\tfrac19 .
\end{align*}
Since $\frac14\ge2a$, equation~\eqref{eq:energy} and Lemma~\ref{lem:rank} for $k\ge2$ give $Q\ge c+\frac{10}9a+\frac12\rho$. This exceeds $c+a+\rho=\frac14$ by the last inequality in~\eqref{eq:num}.

\subsection{Atoms at an obtuse angle}
Let $\theta<\pi/4$.
Let $F=\frac12(\phi_{u_+}+\phi_{u_-})$, $F'=dF/d\theta$ in $L^2$ of the Gaussian measure, and $x=2\theta\in(0,\frac\pi2)$. From~\eqref{eq:g},
\begin{align*}
 \|F\|^2&=\frac14+\frac{\sin x-x\cos x}{4\pi},\qquad
 \langle F,F'\rangle=\frac{x\sin x}{4\pi},\\
 \|F'\|^2&=\frac{\pi+\sin x+x\cos x}{4\pi} .
\end{align*}
For the last formula, $d\phi_{u_\pm}/d\theta$ has squared norm $\frac12$, and the inner product of the two derivatives is the mixed derivative of $g(-\cos(\theta+\theta'))$ at $\theta'=\theta$. Put
\[
 \lambda=\frac{\langle F,F'\rangle}{\|F'\|^2},\qquad Z=F-\lambda F' .
\]
Then $0<\lambda\le x/\pi\le\frac12$ and $\lambda<\theta<\tan\theta$.

\begin{lemma}\label{lem:Zone}
$\langle Z,\phi_{u_\pm}\rangle=\|Z\|^2>\frac14$.
\end{lemma}
\begin{proof}
By the symmetry exchanging $u_+$ and $u_-$ the two products equal $\langle Z,F\rangle$, which is $\|Z\|^2$ since $Z\perp F'$. Now $\|Z\|^2=\|F\|^2-\langle F,F'\rangle^2/\|F'\|^2$, and multiplying out, $\|Z\|^2>\frac14$ is equivalent to
\[
 \pi(\sin x-x\cos x)>x^2-\sin^2x .
\]
Both sides vanish at zero. Their derivatives are $\pi x\sin x$ and $2(x-\sin x\cos x)$. From $x\le\tan x$ we get $x(1-\sin x)\le\sin x\cos x$, so the second is at most $2x\sin x$.
\end{proof}

\begin{lemma}\label{lem:Zmax}
$\langle Z,\phi_v\rangle\le\|Z\|^2$ for all $v\in S^{d-1}$.
\end{lemma}
\begin{proof}
Let $u_\pm'=du_\pm/d\theta$, $\xi_\pm=v^{\mathsf T}u_\pm$ and $\eta_\pm=v^{\mathsf T}u_\pm'$. By~\eqref{eq:g} the function $\Phi(v)=4\pi\langle Z,\phi_v\rangle$ is
\[
 \Phi=\sum_\pm\Bigl[\sqrt{1-\xi_\pm^2}+\arccos(-\xi_\pm)(\xi_\pm-\lambda\eta_\pm)\Bigr].
\]
It depends only on the projection of $v$ to the plane, a point of the closed unit disk, and the formula defines $\Phi$ on this disk. At an interior point the derivative of $\Phi$ along radial scaling is
\[
 \Phi-\sum_\pm\Bigl(\sqrt{1-\xi_\pm^2}+\frac{\lambda\,\xi_\pm\eta_\pm}{\sqrt{1-\xi_\pm^2}}\Bigr)\ge\Phi-2-2\lambda,
\]
because $\xi_\pm^2+\eta_\pm^2\le1$. It is positive where $\Phi\ge\pi$. By Lemma~\ref{lem:Zone} the maximum of $\Phi$ exceeds $\pi$, so it lies on the unit circle.

The reflection $\epsilon_1\mapsto-\epsilon_1$ exchanges the two atoms and preserves $\Phi$. Since $\phi_v-\phi_{-v}=v^{\mathsf T}X$, also $\Phi(v)-\Phi(-v)=2\pi(S-\lambda C)v^{\mathsf T}\epsilon_2$, and $S-\lambda C>0$. So we may take $v=\cos\beta\,\epsilon_1+\sin\beta\,\epsilon_2$ with $0\le\beta\le\frac\pi2$. Put $C_1=C+\lambda S$ and $S_1=S-\lambda C$, both positive. With $\xi_+=\cos(\beta-\theta)$ and $\xi_-=-\cos(\beta+\theta)$ the formula becomes, for $\beta\le\theta$,
\[
 \Phi=[2S+(\pi-2\theta)C_1]\cos\beta+(\pi+2\beta)S_1\sin\beta,
\]
and for $\beta\ge\theta$
\[
 \Phi=[2C+(\pi+2\theta)S_1]\sin\beta+(\pi-2\beta)C_1\cos\beta .
\]
At $\beta=\theta$ the derivative is zero by symmetry and $\langle Z,F'\rangle=0$. For $0<\beta<\theta$, $\Phi'(\beta)/\sin\beta$ is a constant plus $S_1(\pi+2\beta)\cot\beta$, which decreases strictly because $\sin2\beta<\pi+2\beta$. For $\theta<\beta<\pi/2$, $\Phi'(\beta)/\cos\beta$ is a constant minus $C_1(\pi-2\beta)\tan\beta$, which decreases strictly because $\sin2\beta<\pi-2\beta$. By continuity at the endpoints, $\Phi$ is largest at $\beta=\theta$, that is at $v=u_+$.
\end{proof}

Integrating Lemma~\ref{lem:Zmax} against $\nu^-$ and using equality at $u_\pm$, we get $\langle Z,\int\phi_v\,d\nu\rangle\ge\|Z\|^2$. By Cauchy--Schwarz $Q\ge\|Z\|^2>\frac14$. This completes the proof of Theorem~\ref{thm:main}.

\section{The limit problem}\label{sec:limit}
\begin{proof}[Proof of Corollaries~\ref{cor:lists} and~\ref{cor:listeq}]
Apply Theorem~\ref{thm:main} to $\sum_ix_i\delta_{v_i}$. Adding the weights at equal vectors does not increase the number of positive ones. If $n=p$ and equality holds, the measure has $p$ positive atoms. So all $x_i$ are positive and all $v_i$ are different, there is no negative part, and the measure is $\omega_U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frame}]
By~\eqref{eq:energy}, $G-c\,\mathbf 1\mathbf 1^{\mathsf T}$ is positive semidefinite, so $Gx=0$ implies $\mathbf 1^{\mathsf T}x=0$. Hence $\mathbf 1$ is in the range of $G$. The vector $x_0=G^+\mathbf 1$ satisfies $Gx_0=\mathbf 1$, and $R=\mathbf 1^{\mathsf T}x_0=x_0^{\mathsf T}Gx_0>0$. If $\mathbf 1^{\mathsf T}x=1$, then
\[
 x^{\mathsf T}Gx=\frac1R+\Bigl(x-\frac{x_0}R\Bigr)^{\mathsf T}G\Bigl(x-\frac{x_0}R\Bigr).
\]
So the minimum is $1/R$, and Corollary~\ref{cor:lists} with $n=p=M$ gives the rest.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:limit}]
If $\mu z\le0$, then $\widetilde L\ge C_W$. If $\mu z>0$, the aligned units contribute at least $M|z|$ to $\sum_i|b_i|$, so $|z|\le pB/M$. The numbers $b_i/(Mz)$ have sum one and at most $p$ of them are positive. By Corollary~\ref{cor:lists}
\[
 \widetilde L\ge C_W-2c\mu z+E_pz^2 .
\]
On $[-pB/M,pB/M]$ the right side has its unique minimum at $z_p$, and for $B>0$ this minimum is less than $C_W$. By Corollary~\ref{cor:listeq} equality is the condition stated. It is attained by a $p$-simplex with output weights $Mz_p/p$ and weights zero on the other units. For $p=M$ use the case $n=p$ of Corollary~\ref{cor:lists}.
\end{proof}

\section{Random targets}\label{sec:finite}
We prove Theorem~\ref{thm:finite}. For $t<1$ the probability in it is negative, so let $t\ge1$. Put
\[
 \bar a=\frac1N\sum_na_n,\ \ h_W=\frac1N\sum_na_nw_n,\ \ \delta=\Bigl\|\frac1N\sum_nw_nw_n^{\mathsf T}\Bigr\|_{\rm op}\le1 .
\]
In this section $C_0$ denotes universal constants that may change from line to line.

\begin{lemma}\label{lem:event}
With probability at least $1-3e^{-t^2/2}-e^{-d}$,
\begin{equation}\label{eq:event}
 |\bar a-\mu|\le\frac{At}{\sqrt N},\quad \|h_W\|\le\frac{A(1+t)}{\sqrt N},\quad \delta\le7\sigma^2\Bigl(\frac1d+\frac1N\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
The first estimate fails with probability at most $2e^{-t^2/2}$ by Hoeffding's inequality. By independence and centering $\mathbb E\|h_W\|^2\le A^2/N$, and a change of one pair $(a_n,w_n)$ changes $\|h_W\|$ by at most $2A/N$. So the second fails with probability at most $e^{-t^2/2}$ by the bounded differences inequality. Both inequalities are in~\cite[Theorems~2.2.6 and~2.9.1]{V}. For the third, \eqref{eq:sub}, independence and Markov's inequality for $\exp\bigl(\frac d{\sigma^2}\sum_n(u^{\mathsf T}w_n)^2\bigr)$ give, for each unit vector $u$ and $\lambda>0$,
\[
 \Pr\Bigl\{\frac1N\sum_n(u^{\mathsf T}w_n)^2>\frac{\sigma^2}d\Bigl(\log2+\frac\lambda N\Bigr)\Bigr\}\le e^{-\lambda}.
\]
A maximal $\frac14$-separated set on the sphere has at most $9^d$ points by comparison of volumes, and the largest value of the quadratic form on it is at least $\delta/2$. Take $\lambda=d(1+\log9)$ and a union bound.
\end{proof}

We work on this event. Since $0\le K(s)\le Ds^2$, for every unit $v$
\begin{equation}\label{eq:corr}
 |\mathbb E f_W\phi_v-c\bar a|\le\tfrac14\|h_W\|+DA\delta .
\end{equation}
Two networks with the same $b$ on two $M$-simplices have the same second moment and the same mean output. By~\eqref{eq:corr} their losses differ by at most $4B(\frac14\|h_W\|+DA\delta)$. This also bounds the difference of the minima. Since $\delta\le1$, we have $\delta\le7\sigma^2/d+\sqrt7\sigma/\sqrt N$, and part (i) follows.

\subsection{A bound without the box}
For a competitor $(V,b)$ put $x_i=b_i/M$, $z=\sum_ix_i$, $h_V=\sum_ix_iv_i$, and let $Y_V$ be the sequence with entries $\sqrt{\kappa_k}\sum_ix_iv_i^{\otimes k}(v_i^{\otimes k})^{\mathsf T}$. Let $Y_W$ be the same for $f_W$, with weights $a_n/N$ and directions $w_n$. The excess
\begin{align*}
 \mathcal E&=\|f_{V,b}\|^2-E_Mz^2\\
 &=\tfrac14\|h_V\|^2+\|Y_V\|^2-(E_M-c)z^2
\end{align*}
is nonnegative, by Corollary~\ref{cor:lists} if $z\ne0$. We claim that for the competitors in (ii)
\begin{equation}\label{eq:excess}
 \mathcal E\ge\tfrac16\|h_V\|^2 .
\end{equation}
For an antipodal pair $\mathcal E=\frac14\|h_V\|^2$. Let $M\ge3$. The case $z=0$ is clear, so consider the normalized weights $x_i/z$. If one of them is not positive, Lemma~\ref{lem:rank} with $M-1$ atoms gives $\|Y_V\|^2\ge Dz^2/(M-1)\ge(E_M-c)z^2$. If all are positive, let $A'+B's$ be the tangent of $g$ at $s_M$. Then $B'\ge g'(-\frac12)=\frac16$ and $J'=g(1)-A'-B'>0$. By convexity of $g$
\[
 \|f_{V,b}\|^2\ge A'z^2+B'\|h_V\|^2+J'\sum_ix_i^2\ge E_Mz^2+B'\|h_V\|^2 ,
\]
since $A'+J'/M=E_M$. This is the known argument for weights of one sign.

The second estimate controls large weights that cancel. For all competitors
\begin{equation}\label{eq:cross}
 |\langle Y_W,Y_V\rangle|\le C_0A\bigl(\delta|z|+\sqrt{\delta\,\mathcal E}\,\bigr).
\end{equation}
Let $T_{W,k}$ and $T_{V,k}$ be the matrices in $Y_W,Y_V$ without the factor $\sqrt{\kappa_k}$. Contracting the first index of a unit tensor with $w_n$ and applying Cauchy--Schwarz to the others shows $\|T_{W,k}\|_{\rm op}\le A\delta$. The sum of the singular values of $T_{W,k}$ is at most $A$, so $\|T_{W,k}\|\le A\sqrt\delta$. As $T_{V,k}$ has rank at most $M$, its singular values sum to at most $\sqrt M\|T_{V,k}\|$. Therefore
\[
 |\langle Y_W,Y_V\rangle|\le A\sqrt D\,\min(\sqrt M\,\delta,\sqrt\delta)\,\|Y_V\| .
\]
From $E_M-c\le D/(M-1)\le2D/M$ we have $\|Y_V\|\le\sqrt{\mathcal E}+\sqrt{2D/M}\,|z|$. Using the first member of the minimum for the term with $|z|$ and the second for the other proves~\eqref{eq:cross}.

\subsection{Comparison of the losses}
Let $\beta=z_M$. Then $|\beta|\le A$, and the network $(U,\beta\mathbf 1)$ has $h=0$ and excess zero. It is enough to consider competitors whose loss is at most $L(U,\beta\mathbf 1)$. For them
\[
 \sqrt c\,|z|\le\|f_{V,b}\|\le2\|f_W\|+\|f_{U,\beta\mathbf 1}\|\le\tfrac3{\sqrt2}A .
\]
The loss has the expansion
\begin{align*}
 L(V,b)={}&C_W+E_Mz^2-2c\mu z+\mathcal E\\
 &-2c(\bar a-\mu)z-\tfrac12h_W^{\mathsf T}h_V-2\langle Y_W,Y_V\rangle .
\end{align*}
Subtract the expansion of $L(U,\beta\mathbf 1)$. As $\beta$ minimizes $E_Mz^2-2c\mu z$ over $|z|\le B$, this quadratic exceeds its value at $\beta$ by at least $E_M(z-\beta)^2$. The latter absorbs the term $2c(\bar a-\mu)(z-\beta)$ up to $C_0(\bar a-\mu)^2$. By~\eqref{eq:excess} and~\eqref{eq:cross} the remaining cross terms are at most
\begin{align*}
 &C_0A^2\delta+C_0(\|h_W\|+A\sqrt\delta)\sqrt{\mathcal E}\\
 &\qquad\le\mathcal E+C_0(\|h_W\|^2+A^2\delta).
\end{align*}
Hence $L(U,\beta\mathbf 1)-L(V,b)\le C_0[(\bar a-\mu)^2+\|h_W\|^2+A^2\delta]$, and~\eqref{eq:event} gives (ii).

\subsection{Two units in general position}
Let $M=2$ and let $V$ be any pair. Write $x_1=\frac12(z+\omega)$, $x_2=\frac12(z-\omega)$ and $v_1^{\mathsf T}v_2=2\upsilon^2-1$ with $0\le\upsilon\le1$. As $v_1+v_2$ and $v_1-v_2$ are orthogonal,
\begin{align*}
 \|h_V\|^2&=z^2\upsilon^2+\omega^2(1-\upsilon^2),\\
 \mathcal E&=\tfrac12z^2g(2\upsilon^2-1)+\tfrac12\omega^2\bigl(\tfrac12-g(2\upsilon^2-1)\bigr).
\end{align*}
Since $g'(2\upsilon^2-1)=\frac1\pi\arcsin\upsilon$ and $\upsilon\le\arcsin\upsilon\le\frac\pi2\upsilon$, integration gives
\begin{equation}\label{eq:cubic}
 \frac4{3\pi}\upsilon^3\le g(2\upsilon^2-1)\le\tfrac23\upsilon^3 .
\end{equation}
The chord of the convex function $g$ over $[-1,1]$ gives $\frac12-g(2\upsilon^2-1)\ge\frac12(1-\upsilon^2)$. So $\mathcal E$ is at least a constant times $|z|^2\upsilon^3+\omega^2(1-\upsilon^2)$. With $|z|\le C_0A$ this yields
\[
 \|h_V\|\le C_0\bigl(A^{1/3}\mathcal E^{1/3}+\mathcal E^{1/2}\bigr),
\]
which takes the place of~\eqref{eq:excess}. By Young's inequality $A^{1/3}\|h_W\|\mathcal E^{1/3}$ costs a small multiple of $\mathcal E$ and $C_0A^{1/2}\|h_W\|^{3/2}$. On the event~\eqref{eq:event} the latter is at most $C_0A^2(t/\sqrt N)^{3/2}$. The other terms are as before. This proves (iii) and Theorem~\ref{thm:finite}.

\section{Lower bounds}\label{sec:sharp}
We prove Theorem~\ref{thm:sharp}. Let $k=d/2\ge M$ and split $\mathbb R^d=\mathbb R^k\oplus\mathbb R^k$. Let $w_n$ have independent uniform signs divided by $\sqrt k$ as its first $k$ coordinates and zeros as the others. For a unit vector $u$ and $\zeta=u^{\mathsf T}w_n$ we have $\mathbb E\,e^{\lambda\zeta}\le e^{\lambda^2/(2k)}$, by $\cosh x\le e^{x^2/2}$. With an independent standard Gaussian variable $\gamma$,
\[
 \mathbb E\,e^{d\zeta^2/16}=\mathbb E\,e^{\sqrt{d/8}\,\gamma\zeta}\le\mathbb E\,e^{\gamma^2/8}<2 .
\]
So~\eqref{eq:sub} holds with $\sigma=4$. Let $U$ be an $M$-simplex in the second summand and $\beta=z_M$. As $E_M\in(c,\frac14]$ and $B\ge1$, we have $\beta=c/E_M\in[\frac2\pi,1)$. Every vertex $u$ of $U$ has $\mathbb E f_W\phi_u=c$.

For (i) let $\Sigma=N^{-1}\sum_nw_nw_n^{\mathsf T}$. It has trace one and rank at most $\min(k,N)\ge M-1$, so its $M-1$ largest eigenvalues have sum at least $(M-1)/\min(k,N)$. Take $V$ to be an $M$-simplex in a span of corresponding eigenvectors. Its vertices have mean zero and second moment $1/(M-1)$ times the projection onto that span. Since $K(s)\ge as^2$, the average of $\mathbb E f_W\phi_v$ over the vertices of $V$ is at least $c+a/\min(k,N)$. The second moment of the output is that of $U$. The loss decreases by at least
\begin{equation}\label{eq:gain}
 \frac{2\beta a}{\min(k,N)}\ge\beta a\Bigl(\frac1d+\frac1N\Bigr)\ge\frac1{100}\Bigl(\frac1d+\frac1N\Bigr).
\end{equation}

For (ii) note that $\mathbb E\|h_W\|^2=1/N$ and $\operatorname{Var}\|h_W\|^2\le2/(kN^2)$, because the products $w_n^{\mathsf T}w_{n'}$ for different pairs are uncorrelated with second moment $1/k$. By Chebyshev's inequality $\|h_W\|\ge1/\sqrt{2N}$ with probability at least $1-8/k=1-16/d$. On this event let $\upsilon=\frac14N^{-1/4}$, let $\epsilon$ be a unit vector in the second summand, and take the pair
\[
 \upsilon\frac{h_W}{\|h_W\|}\pm\sqrt{1-\upsilon^2}\,\epsilon
\]
with both weights $\beta$. The linear part of the kernel raises each $\mathbb E f_W\phi_v$ by $\frac14\upsilon\|h_W\|$, and the even part does not lower it. By~\eqref{eq:cubic} the second moment of the output grows by at most $\frac12\beta^2\cdot\frac23\upsilon^3$. So the loss decreases by at least
\[
 \beta\Bigl(\frac{\upsilon\|h_W\|}2-\frac{\upsilon^3}3\Bigr)\ge\beta\Bigl(\frac1{8\sqrt2}-\frac1{192}\Bigr)N^{-3/4}\ge\frac1{100}N^{-3/4}.
\]
The best gain is at least half the sum of this and~\eqref{eq:gain}. This proves (ii). \qed

\section{Scope and reproducibility}
The exact statements concern the limit problem with Gaussian input and rectified linear units. The proof uses the numerical inequalities~\eqref{eq:num} and the nesting of Lemma~\ref{lem:nest}, which are special to this kernel. The argument does not cover other activation functions or other input laws, and for $2\le d<M-1$ the maximum of $R(V)$ is not determined. The audit records 11 of 11 main claims exact in Lean, one compared theorem for each. The audit file of the Lean package counts one claim more for the same theorems, because it treats part (i) of Theorem~\ref{thm:finite} separately from parts (ii) and (iii). The formal proofs share the plan of the text but replace several steps. They use finite approximations of the kernel instead of the spectral argument in Lemma~\ref{lem:nest}, treat both cases of Section~\ref{sec:two} with one test function, and have other numerical constants in Section~\ref{sec:finite}. The accompanying script recomputes the decimal values.

\section{Data availability and use of AI}
The accompanying files give the proofs and the numerical checks. AI systems assisted with the mathematics, formalization and writing. No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Arxiv220508199\allowbreak{}Sharp\allowbreak{}Asymptotics\allowbreak{}Compre} ($360$ public declarations axiom-checked in the sealed snapshot; $359$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $11$ of $11$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $11$ of $17$ ($65\%$) separately compared in pure-kernel Lean~4; $6$ written outside the comparison (some may also have internal deposited Lean proofs).
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 11/11 exact (automated check only). Witnesses (Arxiv220508199SharpAsymptoticsCompre/axioms.out): 10 of 10 binder-inhabitation checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($15$ definitions, $11$ theorem signatures), $10$ of $10$ binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/relu-simplex-conjecture-with-signed-weights}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Signed measures & Lean Kernel & \texttt{Re\penalty5000{}LUSimplex.\allowbreak{}signed\_\allowbreak{}bound} \\
Corollary~\ref{cor:lists}: Finite lists & Lean Kernel & \texttt{Re\penalty5000{}LUSimplex.\allowbreak{}positive\_\allowbreak{}weights} \\
Corollary~\ref{cor:listeq}: Equality for lists & Lean Kernel & \texttt{Re\penalty5000{}LUSimplex.\allowbreak{}list\_\allowbreak{}equality} \\
Proposition~\ref{prop:attain}: Attainment & Lean Kernel & \texttt{Re\penalty5000{}LUSimplex.\allowbreak{}attainment} \\
Proposition~\ref{prop:decrease}: Monotonicity & Lean Kernel & \texttt{Re\penalty5000{}LUSimplex.\allowbreak{}strict\_\allowbreak{}decrease} \\
Theorem~\ref{thm:frame}: Frame conjecture & Lean Kernel & \texttt{Re\penalty5000{}LUSimplex.\allowbreak{}frame\_\allowbreak{}objective} \\
Theorem~\ref{thm:limit}: Limit loss & Lean Kernel & \texttt{Re\penalty5000{}LUSimplex.\allowbreak{}clipped\_\allowbreak{}optimum} \\
Theorem~\ref{thm:finite}: Random targets & Lean Kernel & \texttt{Re\penalty5000{}LUSimplex.\allowbreak{}finite\_\allowbreak{}targets} \\
Theorem~\ref{thm:sharp}: Lower bounds & Lean Kernel & \texttt{Re\penalty5000{}LUSimplex.\allowbreak{}sharp\_\allowbreak{}rates} \\
Lemma~\ref{lem:gauss}: Gaussian kernel & Lean Kernel & \texttt{Re\penalty5000{}LUSimplex.\allowbreak{}gaussian\_\allowbreak{}kernel} \\
Lemma~\ref{lem:energy}: Gaussian energy & Lean Kernel & \texttt{Re\penalty5000{}LUSimplex.\allowbreak{}gaussian\_\allowbreak{}energy} \\
Lemma~\ref{lem:rank}: If $\nu$ has mass one and at most $p$ positive atoms carry $\nu^+$, then $\|T_k\|^2\ge1/p$ for all $k$. & Written & Not in Lean; see the text \\
Lemma~\ref{lem:nest}: Nesting of the even power series & Written & Not in Lean; see the text \\
Lemma~\ref{lem:test}: Test vectors for three or more positive atoms & Written & Not in Lean; see the text \\
Lemma~\ref{lem:Zone}: $\langle Z,\phi_{u_\pm}\rangle=\|Z\|^2>\frac14$. & Written & Not in Lean; see the text \\
Lemma~\ref{lem:Zmax}: $\langle Z,\phi_v\rangle\le\|Z\|^2$ for all $v\in S^{d-1}$. & Written & Not in Lean; see the text \\*
Lemma~\ref{lem:event}: Probability of the three bounds for random targets & Written & Not in Lean; see the text \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\end{document}